\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,enumitem,booktabs,xcolor}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Rational relations among Lambert sums over quadratic forms},
 pdfsubject={Binary quadratic forms, linear independence and Erdos Problem 257}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\eps}{\varepsilon}
\newcommand{\OK}{\mathcal O_K}
\newcommand{\val}{\mathcal V}
\newcommand{\pr}{\mathcal P}
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\begin{document}
\begin{center}
{\fontsize{15.5}{20}\selectfont\bfseries Rational relations among Lambert sums over quadratic forms\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}
\begin{abstract}
For an integer \(b\ge2\), sum \(1/(b^n-1)\) over exponents \(n\) selected
by which of finitely many integral binary quadratic forms represent them.
We allow congruence conditions and primitive representations. We prove
that a rational linear combination of such sums at powers of \(b\) is
rational exactly when the weights cancel at each exponent over the common
base \(b\). We also show that after changes at
\(X^{o(1)}\) exponents up to \(X\), eventual cancellation is necessary and sufficient.

For \(r\) distinct odd primes \(q\), we prove that each of the \(2^r\)
patterns of representation by \(x^2+qy^2\) occurs on a positive proportion
of the primes. We establish linear independence over \(\Q\) of \(1\) and
the sums for all patterns at all positive powers of \(b\). We obtain the
same independence for the sums over the values of \(x^2+ky^2\) as \(k\)
ranges over all positive squarefree integers.
\end{abstract}

\section{Four sums from two questions}

For each positive integer \(n\), ask whether it can be written as \(x^2+3y^2\)
and whether it can be written as \(x^2+11y^2\), with integer coordinates.
Put \(1/(2^n-1)\) into one of four sums according to the two answers.
Count the term once, however many representations there are.
\[
\begin{array}{lcccc}
\toprule
 &\text{both}&\text{first only}&\text{second only}&\text{neither}\\
\midrule
\text{Least exponent}&1&3&11&2\\
\text{Sum}&A&B&C&D\\
\bottomrule
\end{array}
\]
Could the two forms give sums that differ by a rational number?
Their common terms cancel, leaving
\[
                 (A+B)-(A+C)=B-C.
\]
Even irrationality of each of \(B,C,B+C\) would leave this question open.
We prove that \(1,A,B,C,D\) are linearly independent over \(\Q\).
They remain independent when we include all four sums at each of the
bases \(4,8,16,\ldots\) as well.

Erd\H{o}s and Graham asked whether every infinite selection of exponents
gives an irrational sum at base two \cite[p.~62, (iii)]{EG}. This is
\href{https://www.erdosproblems.com/257}{Erd\H{o}s Problem 257}.
For selections made by combining any finite list of representation
questions about binary quadratic forms, we determine exactly which
rational linear combinations are rational. At a fixed base, the only way
is to cancel the weight of every exponent separately.

The example illustrates two separate issues. Do all four pairs of answers
occur? Here four small integers settle that. Can the sums cancel in any
further way? To rule this out we find primes \(p\) such that replacing \(n\) by \(pn\)
preserves \emph{both} answers for every \(n\). One such prime is
\[
             397=17^2+3\cdot6^2=1^2+11\cdot6^2.
\]
Any weights assigned to the four columns then repeat under multiplication
by \(397\). We will find enough such primes to apply a theorem from our
earlier work \cite[Theorem~3(i)]{Power}. It says that if a Lambert sum
with bounded integer coefficients is rational and infinitely many
coefficients are nonzero, multiplication by almost every prime must
change the coefficient at many exponents.

\subsection{Which exponents may be selected?}

Write \(\N=\{1,2,\ldots\}\). For a set \(S\subseteq\N\) and an integer \(b\ge2\) put
\[
             L_b(S)=\sum_{n\in S}\frac{1}{b^n-1}.
\]
Write \(\val(Q)\) for the positive values taken on \(\Z^2\) by an integral
binary quadratic form \(Q(x,y)=ax^2+cxy+dy^2\) of any discriminant.

A \emph{representation test} asks whether \(Q(x,y)=n\) has an integral
solution. One may require \((x,y)\) to lie in specified residue classes
modulo a fixed positive integer, and one may require the solution to be
primitive, meaning \(\gcd(x,y)=1\). These requirements concern the same solution.
For example \(12=1^2+11\cdot1^2\) passes the second form's primitive
test, whereas \(3\) fails even the unrestricted test. Multiplication by
a square can therefore change an answer.

Call a set \(S\) a \emph{selection} if membership is determined by the answers
to finitely many such tests and by \(n\) modulo a fixed positive integer.
Any fixed rule for combining these data is allowed. Write \(\ind_S\) for
the indicator of \(S\).

\begin{theorem}\label{th:main}
Let \(S_1,\ldots,S_t\) be selections, let \(j_1,\ldots,j_t\) be positive
integers and let \(c_1,\ldots,c_t\in\Q\). Then
\begin{equation}\label{eq:exact}
 \sum_{i=1}^t c_i L_{b^{j_i}}(S_i)\in\Q
 \quad\Longleftrightarrow\quad
 \sum_{\substack{1\le i\le t\\ j_i\mid n}} c_i\ind_{S_i}(n/j_i)=0
                    \quad\text{for every } n\in\N .
\end{equation}
The rational value in \eqref{eq:exact} is necessarily zero.

Now add or remove exponents to obtain sets \(A_i\) satisfying, for every \(\eta>0\),
\begin{equation}\label{eq:edits}
 \#\big((A_i\mathbin{\triangle} S_i)\cap[1,X]\big)=O_\eta(X^\eta).
\end{equation}
Then \eqref{eq:exact} holds with the \(A_i\) in place of the \(S_i\) and
\emph{every \(n\)} replaced by \emph{all sufficiently large \(n\)}.
\end{theorem}

The divisibility condition puts all terms over the same denominators.
For example, \(1/(4^m-1)\) contributes at \(n=2m\).
At a single base, one failure of \(\sum_i c_i\ind_{S_i}=0\) proves
irrationality. In particular every nonempty selection is infinite and
has an irrational sum. Condition~\eqref{eq:edits} permits changes at
any subset of the powers of two. Even one change can add a nonzero
rational number, which explains the need for eventual cancellation.

\begin{corollary}\label{cor:cells}
Partition \(\N\) by the complete list of answers to the tests and the residue
of \(n\). At any fixed base \(b\), the sums over the nonempty parts, together
with \(1\), are linearly independent over \(\Q\).
\end{corollary}
\begin{proof}
At an exponent in a given part, only the coefficient of that part occurs
in \eqref{eq:exact}.
\end{proof}

There is a distinction between one base and several. For the partition
by parity, the sum over the even integers at base \(b\) equals
the sum over \emph{both} parts at base \(b^2\). In Section~\ref{sec:patterns}
we show why the opening example admits no such relation.

\subsection{Earlier work}

For a residue rule alone the fixed-base conclusion follows from Luca and
Tachiya \cite[Theorem~1.1]{LT}, \cite[Theorem~A]{LTR}. Duverney and Tachiya
\cite[Example~1.2]{DT} proved linear independence for sums over the values of
\(x^2+y^2\) at powers of one base. Their example also allows powers of the
exponents and negative integer bases.

Our earlier variation theorem \cite[Theorem~1(ii)]{Variation} suffices for
a single nonempty selection. For signed combinations we use the estimate
in \cite[Theorem~3(i)]{Power}. We need a positive proportion of primes
that work for all the forms at once.

\section{Multiplying and dividing by a prime}\label{sec:matrix}

Jongsma \cite[Theorem~1.3]{J} proves base-two irrationality for the values
of \(x^2+ky^2\) when, for some \(D\), every prime \(p\equiv1\bmod D\)
is represented by the form. His proof is elementary. He points out that
\(k=11\) falls outside this hypothesis. Yet the key step in his proof
works for any single represented prime, even for \(k=11\).

For \(x^2+11y^2\) the equality \(397=1^2+11\cdot6^2\) gives two ways
to multiply a value by \(397\). The matrices
\[
               M_+=\mat{1}{-66}{6}{1},\qquad
               M_-=\mat{1}{66}{-6}{1}
\]
both do this, and their product is \(397I\). For example, \(M_+\) takes
\((1,1)\) to \((-65,7)\), a representation of \(397\cdot12\).
Applying \(M_-\) gives \((397,397)\), so we can divide both coordinates
by \(397\) and recover the original pair.

The difficulty is to start with \emph{any} representation of \(397n\).
We do not know how it arose. Jongsma's argument \cite[Lemma~3.1]{J} picks a sign
by factoring a difference of squares modulo the prime. For a general form
we find the sign by looking at a line in the plane modulo \(p\).

\begin{lemma}\label{lem:matrix}
Let \(Q(x,y)=ax^2+cxy+dy^2\) have nonzero discriminant
\(\Delta=c^2-4ad\). Suppose that \(p\nmid 2\Delta\) is a prime and
\[
                  p=u^2-\Delta v^2,\qquad u,v\in\Z .
\]
Then \(n\in\val(Q)\) if and only if \(pn\in\val(Q)\).
If \(u\equiv1\) and \(v\equiv0\pmod m\), the equivalence holds for each
specified residue class of the representing pair modulo \(m\).
In both assertions one may require primitive representations on both sides.
\end{lemma}

\begin{proof}
We want two transformations whose product is \(pI\). Write
\[
       T=\mat{-c}{-2d}{2a}{c},\qquad M_\pm=uI\pm vT.
\]
The vector \(Tz\) is obtained by turning the gradient of \(Q\) at \(z\)
through a right angle. Thus \(Q(z+tTz)\) has no linear term in \(t\).
Direct multiplication gives
\[
      T^2=\Delta I,\qquad Q(Tz)=-\Delta Q(z),\qquad
      \det[z,Tz]=2Q(z).
\]
Consequently
\begin{equation}\label{eq:mult}
        M_+ M_-=pI,\qquad Q(M_\pm z)=pQ(z).
\end{equation}

For the forward implication either sign works without primitivity.
If \(z\) is primitive, no prime other than \(p\) can divide both coordinates
of \(M_\pm z\), by \eqref{eq:mult}. Also \(p\nmid u\), since otherwise
\(p\mid v\) and \(p^2\mid p\). As the two images add to \(2uz\),
at least one is nonzero modulo \(p\). Choose that sign.

Conversely, let \(Q(w)=pn\). If \(w\equiv0\pmod p\), both images are
divisible by \(p\). Otherwise \(\det[w,Tw]=0\bmod p\) gives \(Tw=\lambda w\)
over \(\F_p\). Applying \(T\) twice yields \(\lambda^2=\Delta\) in \(\F_p\), so
\[
                  (u+v\lambda)(u-v\lambda)=0\quad\text{in }\F_p .
\]
In either case we can take \(z=M_\pm w/p\) integral. Then \(Q(z)=n\)
and \(M_\mp z=w\). Every common divisor of the coordinates of \(z\) divides both coordinates of \(w\). Under the congruence hypotheses both matrices reduce to \(I\)
modulo \(m\), so the input and output pairs in either direction are congruent.
\end{proof}

The proof works even when \(p\mid n\). For the other form in the introduction,
\(397=17^2+12\cdot3^2\) gives the required multiplier for \(\Delta=-12\).
Both answers therefore repeat under multiplication by \(397\).

\section{Primes that work for every test}\label{sec:primes}

\begin{lemma}\label{lem:primes}
Fix a finite list of selections and an integer \(h\ge1\).
There are a constant \(\rho>0\) and a set of primes \(\pr\), all coprime to \(h\),
such that
\begin{equation}\label{eq:density}
     \#(\pr\cap[Z,2Z])\sim\rho Z/\log Z ,
     \qquad \ind_S(p^2 n)=\ind_S(n)
     \quad(S\text{ on the list},\ p\in\pr,\ n\ge1).
\end{equation}
If the tests all have nonzero discriminant, one may replace \(p^2\) by \(p\).
\end{lemma}

\begin{proof}
Take a common multiple \(m\) of all moduli, including those on the coordinates.
We want \(p\equiv1\bmod m\), and for each nonzero discriminant we want
\begin{equation}\label{eq:wanted}
       p=u^2-\Delta v^2,\qquad (u,v)\equiv(1,0)\pmod m .
\end{equation}
The pair may depend on the form. The prime must be the same throughout.

First consider the simpler case \(\Delta<0\) with unrestricted coordinates.
By Cox \cite[Lemma~9.3 and Theorem~9.4]{Cox}, away from the primes dividing
\(2\Delta\), the norm equation in \eqref{eq:wanted} holds exactly when \(p\)
splits completely in the ring class field of \(\Z[\sqrt{\Delta}]\).
These fields are Galois over \(\Q\). A prime splitting completely in their
compositum splits completely in each of them. This is why different forms
can share primes even if we do not know a progression of suitable primes.

\paragraph{Prescribing both coordinates.}
A solution of the norm equation alone need not preserve residues.
For example, the first matrix in Section~\ref{sec:matrix} sends
\((1,1)\) to \((-65,7)\), changing both residues modulo \(5\). To arrange that both matrices act as the identity,
we impose a congruence on the element whose norm is \(p\).

Suppose \(\Delta\) is nonsquare, of either sign. Write \(K=\Q(\sqrt{\Delta})\),
let \(\OK\) be its ring of integers and put \(f=[\OK:\Z[\sqrt{\Delta}]]\).
Use the ray class field of \(K\) for the modulus with finite part
\(mf\OK\) and all real places included. We recall the precise property
needed here \cite[Definition~21.3]{Artin}, \cite[Section~22.5]{Ray}.
A prime ideal away from the modulus that splits completely in this field
has trivial ray class. It is generated by an element \(\alpha\equiv1\bmod mf\OK\)
positive at every real embedding.

If a rational prime \(p\) splits completely in the Galois closure over \(\Q\)
of this field, a prime ideal above it in \(K\) has norm \(p\) and splits
completely in the ray class field. A generator as above is integral because
the ideal is integral. Its norm is \(+p\), by the sign condition for real \(K\)
and automatically for imaginary \(K\). The index \(f\) ensures that \(f\OK\subseteq\Z[\sqrt{\Delta}]\). Hence
\[
            \alpha\in 1+mf\OK\subseteq 1+m\Z[\sqrt{\Delta}].
\]
Writing \(\alpha=u+v\sqrt{\Delta}\) gives exactly \eqref{eq:wanted}.

For \(\Delta=s^2\) with \(s>0\), require \(p\equiv1\bmod 2sm\).
Then \(u=(p+1)/2\), \(v=(p-1)/(2s)\) satisfy \eqref{eq:wanted}.

\paragraph{One common field.}
Include a cyclotomic field imposing all the required congruences on \(p\),
and take its compositum with the finitely many Galois closures just described.
Call the resulting finite Galois extension \(L/\Q\).
Take for \(\pr\) the rational primes splitting completely in \(L\), omitting
those dividing \(2hm\) or any nonzero discriminant. By the Chebotarev
density theorem in its prime-counting form \cite[p.~2]{Cheb}, the count up to \(Z\)
is asymptotic to \(Z/([L:\Q]\log Z)\). Subtracting this from the count up
to \(2Z\) gives \eqref{eq:density} with \(\rho=1/[L:\Q]\). Lemma~\ref{lem:matrix} now preserves every test of nonzero
discriminant under multiplication by \(p\), hence also by \(p^2\).

\paragraph{Why the square is useful.}
The values of \(x^2\) are preserved by multiplication by \(p^2\), whereas
multiplication by \(p\) takes \(1\) out of the set. Every nonzero form of
discriminant zero becomes \(eX^2\), with \(e\in\Z\setminus\{0\}\), after
an invertible integral change of coordinates. Indeed it is a rational
multiple of the square of a primitive integral linear form, which can be
completed to a unimodular pair. Evaluating at \(X=1\) gives integrality
of \(e\). The change preserves primitivity and transports residue classes.

Omit the finitely many primes dividing such \(e\). To represent \(p^2n\)
replace \(X\) by \(pX\), preserving its residue. In the primitive case
choose the second coordinate \(Y'\equiv Y\bmod m\) coprime to \(pX\).
Keep \(Y'=Y\) if \(p\nmid Y\). If \(p\mid Y\), then \(p\nmid mX\),
so \(Y'=Y+mX\) works.
Conversely \(eX^2=p^2n\) forces \(p\mid X\), and replacing \(X\) by \(X/p\)
preserves the residue and any primitivity. The zero form never represents
a positive integer. This proves the lemma.
\end{proof}

\section{From repeated answers to rational relations}\label{sec:relations}

For a bounded integer sequence \(a\), put
\[
 L_b(a)=\sum_{n\ge1}\frac{a(n)}{b^n-1},\qquad
 E_a(p;Y)=\#\{n\le Y:a(p^2n)\ne a(n)\}.
\]
Here the cutoff applies to \(n\). The larger argument can reach \(p^2Y\).
We use the following special case of our power-classes theorem.

\begin{quote}
If \(a\) has infinite support and \(L_b(a)\in\Q\), then for every
\(\eps>0\) there are \(C,\delta>0\) such that, for all sufficiently large \(Z\),
\begin{equation}\label{eq:analytic}
 \#\{p\in[Z,2Z]:p\text{ prime},\ E_a(p;Z^C)\le Z^\delta\}
                      <\eps Z/\log Z .
\end{equation}
\hfill\cite[Theorem~3(i), \(r=2\)]{Power}
\end{quote}

The estimate allows both signs. Its proof adapts Erd\H{o}s's method of
controlling a block of divisor sums \cite[pp.~63--64]{E48} and uses
Ringer's change of one prime power \cite[Appendix~F.11.1]{Ringer}
to compare two such blocks \cite[Sections~5--7]{Power}.
We use \eqref{eq:analytic} as a theorem. The issue here is whether
the exceptional primes it permits can include all of \(\pr\).

\begin{proof}[Proof of Theorem~\ref{th:main}]
Clear denominators so that the \(c_i\) are integers. Put
\[
 a_0(n)=\sum_{i:j_i\mid n}c_i\ind_{S_i}(n/j_i),\qquad
 a(n)=\sum_{i:j_i\mid n}c_i\ind_{A_i}(n/j_i).
\]
Both sequences are bounded. Grouping absolutely convergent series gives
\(\sum_i c_i L_{b^{j_i}}(A_i)=L_b(a)\), and likewise for \(a_0\).

Apply Lemma~\ref{lem:primes} with \(h=\prod_i j_i\). For \(p\in\pr\),
\(j_i\mid p^2n\) if and only if \(j_i\mid n\). Consequently
\begin{equation}\label{eq:repeat}
                     a_0(p^2n)=a_0(n) \qquad(n\in\N).
\end{equation}
The set \(F=\{n:a(n)\ne a_0(n)\}\) is contained in the union of the
dilates \(j_i(A_i\mathbin{\triangle} S_i)\), so
\(F(X)=\#(F\cap[1,X])=O_\eta(X^\eta)\) for every \(\eta>0\).

Suppose \(L_b(a)\in\Q\) and \(a\) has infinite support. Take
\(\eps=\rho/2\) in \eqref{eq:analytic}, then fix the resulting \(C,\delta\).
For \(p\in\pr\cap[Z,2Z]\), each discrepancy requires \(n\in F\) or \(p^2n\in F\).
Thus
\[
 E_a(p;Z^C)\le F(Z^C)+F(4Z^{C+2})=O(Z^{\delta/2}),
 \qquad \eta=\frac{\delta}{2(C+2)} .
\]
Every such prime is counted in \eqref{eq:analytic} for large \(Z\),
contradicting \eqref{eq:density}. Hence \(a\) vanishes eventually.
The converse holds because the remaining sum is finite.

For the original selections, a single nonzero \(a_0(n)\) repeats at
infinitely many \(p^2n\) by \eqref{eq:repeat}. Thus eventual vanishing
forces identical vanishing.
\end{proof}

\begin{corollary}\label{cor:stable}
Any family of sums in Theorem~\ref{th:main} that is linearly independent
together with \(1\) remains so after changes satisfying \eqref{eq:edits}.
\end{corollary}
\begin{proof}
A dependence uses only finitely many sums. With the notation above some
\(a_0(n)\) must be nonzero. For \(p\in\pr\cap[Z,2Z]\), the numbers \(p^2n\)
are distinct and at most \(4nZ^2\). Only \(O_n(Z^{1/2})\) of them can lie in
\(F\), taking \(\eta=1/4\). The others give nonzero values of \(a\) arbitrarily
far out, contradicting Theorem~\ref{th:main}.
\end{proof}

\section{When two forms give a relation}\label{sec:two}

For a positive definite form \(Q\) put \(U_b(Q)=L_b(\val(Q))\).
If two forms represent different sets of positive integers, even one
difference can be detected in a rational relation. The classification of
the exceptional pairs is classical.

\begin{corollary}\label{cor:two}
For positive definite integral binary forms \(Q,R\), the numbers
\(1,U_b(Q),U_b(R)\) are linearly independent over \(\Q\) except in the
following cases, in both of which \(U_b(Q)=U_b(R)\).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item The forms are equivalent under \(\GL_2(\Z)\).
\item Up to interchanging the forms and making separate changes of
variables in \(\GL_2(\Z)\), they are
\[
              e(x^2+xy+y^2),\qquad e(x^2+3y^2)
              \qquad(e\in\N).
\]
\end{enumerate}
\end{corollary}

\begin{proof}
Two distinct nonempty sets have linearly independent indicator functions.
An exponent belonging to just one of them forces its coefficient to vanish,
and any member of the other set then forces the remaining coefficient to
vanish. Theorem~\ref{th:main} thus reduces dependence to equality of the
positive value sets. Adjoining \(0\) gives the full value sets.
The Delone--Watson classification, in the form stated by Fouvry and Koymans
\cite[Theorem~1.1]{FK}, gives precisely the two cases.
\end{proof}

Here equivalence means a change of the two variables by an integral matrix
of determinant \(1\) or \(-1\). One can see the exceptional equality directly. Write \(H=x^2+xy+y^2\).
At least one of \(x,y,x+y\) is even. By interchanging \(x,y\) or using
\(H(-x-y,y)=H(x,y)\), make the first coordinate even. Now
\(H(2s,t)=(s+t)^2+3s^2\), and every pair \((s+t,s)\) can occur.

\section{Independence across powers of the base}\label{sec:patterns}

In a relation involving several bases, an exponent \(n\) can receive
contributions from every index \(j\) dividing \(n\). Our aim is to find
one exponent with just one contribution. We give two ways to do this.

\subsection{One form from each quadratic field}

\begin{theorem}\label{th:fields}
Let \(Q_i\) be integral binary quadratic forms, each taking a positive
value, with nonsquare discriminants \(\Delta_i\). Suppose the fields
\(\Q(\sqrt{\Delta_i})\) are pairwise distinct. For each \(i\) take \(S_i\)
to be either all positive values of \(Q_i\) or all its positive values
at primitive pairs. Then
\[
                1,\qquad L_{b^j}(S_i)\quad(i\text{ arbitrary},\ j\ge1)
\]
are linearly independent over \(\Q\). The conclusion persists under
\eqref{eq:edits}.
\end{theorem}

In particular, for each squarefree \(k\ge1\) let \(S_k\) be the set of
positive integers represented by \(x^2+ky^2\). The field is \(\Q(\sqrt{-k})\), so distinct squarefree \(k\) give
distinct fields. We may vary \(k\) and \(j\) independently across the whole
family.

\begin{proof}
It suffices to exclude finite relations for the original sets, by
Corollary~\ref{cor:stable}. Dividing a form by its content \(g\), the positive
gcd of its coefficients, replaces its index \(j\) by \(jg\) since
\(L_{b^j}(gS)=L_{b^{jg}}(S)\). The field is unchanged and distinct indices
for that form remain distinct. We may thus suppose every form has content one.

Suppose a nontrivial finite combination of the sums is rational.
Omit zero coefficients. Choose one form \(Q_i\) occurring in it, and let \(j_0\)
be its least remaining index. Write \(h\) for the product of all the indices.
We will find a value \(w\) of \(Q_i\), coprime to \(h\), such that each competing form is ruled out by some prime dividing \(w\)
exactly once. The prime may depend on the competing form.

For each other \(Q_k\), choose a distinct odd prime \(\ell_k\) away from
\(h\) and all the discriminants which splits in \(\Q(\sqrt{\Delta_i})\)
and is inert in \(\Q(\sqrt{\Delta_k})\). This is possible by Chebotarev
\cite[p.~2]{Cheb} in the biquadratic compositum of the two fields.
Equivalently \(\Delta_i\) is a nonzero square modulo \(\ell_k\)
and \(\Delta_k\) is a nonsquare. Thus \(Q_i=0\) defines two distinct lines
over \(\F_{\ell_k}\), whereas \(Q_k=0\) has only the zero solution. Thus every value of \(Q_k\) divisible by
\(\ell_k\) is divisible by \(\ell_k^2\), since both coordinates have to be
divisible by \(\ell_k\).

Choose a nonzero point on one of the lines for \(Q_i\), and lift it to an
integer pair \(z\). Only one linear factor vanishes there, so some partial
derivative \(\partial_s Q_i(z)\) is a unit modulo \(\ell_k\). With \(e_s\)
the corresponding coordinate vector we have
\[
 \frac{Q_i(z+t\ell_k e_s)}{\ell_k}
 \equiv \frac{Q_i(z)}{\ell_k}+t\,\partial_s Q_i(z)\pmod{\ell_k}.
\]
Choose \(t\) to make this residue \(1\). This fixes a pair modulo
\(\ell_k^2\) at which the value is divisible by \(\ell_k\) exactly once.

For every prime dividing \(h\), choose coordinates where \(Q_i\) is nonzero
modulo that prime. One of \((1,0),(0,1),(1,1)\) works because the content
is one. The Chinese remainder theorem combines all these conditions.

We may ensure the value is positive, even for an indefinite form.
Add to the chosen pair a sufficiently large multiple of the combined
modulus times a vector at which \(Q_i\) is positive. Finally divide both
coordinates by their gcd. The gcd is coprime to \(h\) and to every \(\ell_k\),
so the resulting value \(w\) still has all required properties and comes
from a primitive pair.

\smallskip
At \(n=j_0w\) only indices dividing \(j_0\) can contribute in
\eqref{eq:exact}, since \((w,h)=1\). For \(Q_i\) this leaves just \(j_0\).
For \(Q_k\) every quotient \(n/j\) under consideration still has exactly
one factor \(\ell_k\). Hence the coefficient at \(n\) equals the nonzero
coefficient of the chosen sum, contradicting Theorem~\ref{th:main}.
\end{proof}

\paragraph{When one prime no longer suffices.}
Take \(1\le j\le6\). For \(x^2+ky^2\) with \(k=1,2,3\), the primes
\[
            29=5^2+2^2,\qquad 11=3^2+2\cdot1^2,\qquad
            7=2^2+3\cdot1^2
\]
each single out the indicated form. The first form misses \(11,7\) modulo \(4\),
the second misses \(29,7\) modulo \(8\), and the third misses \(29,11\)
modulo \(3\). For instance, if the first form has least index
\(4\), take \(n=4\cdot29\). The other forms could contribute at indices
\(1,2,4\). But \(29\) divides each of \(n,n/2,n/4\) exactly once and
\(-2,-3\) are nonsquares modulo \(29\).

Now add \(x^2+6y^2\). No prime singles it out. Every prime it represents
exceeds \(3\) and is a square modulo \(3\). It is therefore \(1\bmod3\)
and is also represented by \(x^2+3y^2\)
\cite[\S3.1]{J}. Neither \(11\) nor \(29\) is \(1\bmod3\), yet their
product singles out the fourth form.
\[
                     11\cdot29=319=5^2+6\cdot7^2.
\]
The factor \(11\) excludes the first and third forms since \(-1,-3\)
are nonsquares modulo \(11\). The factor \(29\) excludes the second.
If \(j_0\) is the least index of the fourth form, both primes still divide
every integral quotient \(319j_0/j\) exactly once, since \(j_0,j\le6\).

\paragraph{Two forms in the same field.}
The restriction on fields cannot be dropped. Write \(S=\val(x^2+y^2)\) and
\(T=\val(x^2+4y^2)\). An integer in \(S\) fails to be in \(T\) precisely
when it is \(2\bmod4\), since then both coordinates are odd.
The identity \(2(x^2+y^2)=(x+y)^2+(x-y)^2\) and its inverse on pairs
of the same parity show that the even members of \(S\) are \(2S\).
Applying this twice shows that the multiples of four in \(S\)
are \(4S\). Thus \(\ind_T=\ind_S-\ind_{2S}+\ind_{4S}\), giving
\[
                     L_b(T)=L_b(S)-L_{b^2}(S)+L_{b^4}(S).
\]

\subsection{All answer patterns at once}

Independence of the sums for individual forms does not tell us what
happens to their intersections. For \(r\) forms the individual sums give
only \(r\) combinations of the \(2^r\) possible sums. Here is a family
where we can separate all of them.

\begin{theorem}\label{th:patterns}
Let \(q_1,\ldots,q_r\) be distinct odd primes. For \(I\subseteq\{1,\ldots,r\}\)
put
\[
    S_I=\big\{n\in\N:\{i:n\in\val(x^2+q_i y^2)\}=I\big\}.
\]
The primes in each \(S_I\) have positive relative density.
The numbers
\[
                  1,\qquad L_{b^j}(S_I)\quad(I\subseteq\{1,\ldots,r\},\ j\ge1)
\]
are linearly independent over \(\Q\), even after changes satisfying
\eqref{eq:edits}.
\end{theorem}

\begin{proof}
Throughout the prime-counting argument, discard the finitely many primes
dividing \(2q_1\cdots q_r\).
Fix the desired set \(I\) of yes answers. For \(i\in I\), take the ring
class field of \(\Z[\sqrt{-q_i}]\), and let \(H\) be their compositum,
with \(H=\Q\) if \(I\) is empty. Complete splitting in \(H\) guarantees
all the yes answers by Cox \cite[Theorem~9.4]{Cox}. For each \(k\notin I\)
we ask that \(p\) be inert in \(K_k=\Q(\sqrt{-q_k})\).
Then \(x^2+q_k y^2\equiv0\bmod p\)
forces \(p\mid x,y\), so the value cannot equal \(p\).

The key point is that every no answer has its own ramified prime.
For \(i\in I\), the ring class field can ramify only at \(2\) and \(q_i\).
The order has discriminant \(-4q_i\), and the extension over its quadratic
field is unramified away from its conductor \cite[Proposition~2.1]{Voight}.
Consequently \(q_k\) is unramified in \(H\) and in every other \(K_l\)
with \(l\ne k\), but ramifies in \(K_k\). A compositum of fields unramified
at \(q_k\) remains unramified there. Thus \(K_k\) is not contained in the
compositum of \(H\) and the other quadratic fields for the no answers.

Adjoining these quadratic fields one at a time therefore doubles the
degree at each step. Over \(H\) the Galois group embeds by restriction
in a product of \(r-|I|\) groups of order two and has the full product
order. In particular there is an automorphism fixing \(H\) and acting
nontrivially on every \(K_k\) for \(k\notin I\). Its conjugates over \(\Q\)
have the same restrictions since \(H/\Q\) is Galois and each \(K_k/\Q\)
is quadratic. Chebotarev \cite[p.~2]{Cheb} gives a positive proportion
of primes with this Frobenius class. They have exactly the required answers.
Inertness suffices for a no answer, but a prime that splits in \(K_k\)
can also fail the test. To count the whole pattern, take the compositum of
\emph{all} \(r\) ring class fields. By Cox's criterion the pattern specifies
a union of conjugacy classes, so Chebotarev gives its relative density.

Suppose a nonzero finite rational linear combination of the sums is rational.
Choose the least index \(j_0\) used, and a pattern \(I\)
with nonzero coefficient there. Take a prime \(p\in S_I\) larger than
all indices used. At \(n=j_0p\) a contributing index must divide \(j_0\),
hence must equal \(j_0\). Only pattern \(I\) contributes. This contradicts
\eqref{eq:exact}, and Corollary~\ref{cor:stable} handles the changes.
\end{proof}

For \((q_1,q_2,q_3)=(3,11,17)\), the following primes illustrate the last
step. The top row gives the coefficients \(q_i\) for the yes answers.
\begin{equation}\label{eq:table}
\begin{array}{c|cccccccc}
 &\varnothing&3&11&17&3,11&3,17&11,17&3,11,17\\
\hline
p &23&19&47&149&103&157&53&1237
\end{array}
\end{equation}
For example \(53=3^2+11\cdot2^2=6^2+17\cdot1^2\), whereas \(53\equiv2\bmod3\)
rules out \(x^2+3y^2\). For the sum over this pattern at base \(b^4\), the exponent
\(4\cdot53\) illustrates why we choose the \emph{least} index first. Its
divisors include \(1,2,4\). If all the indices in a proposed relation lie
between \(4\) and \(52\), only \(4\) can contribute. For a longer list,
the theorem supplies a prime of the same pattern larger than every index.

\section*{Verification}
Run \texttt{python3 checks/check.py} from the verification archive's root.
The program checks both directions of Lemma~\ref{lem:matrix}, including
\(24{,}320\) comparisons for five positive definite forms. It also tests
the rank-one case, sparse changes, Corollary~\ref{cor:two} and the examples
in Section~\ref{sec:patterns}, including \(319\) and \eqref{eq:table}.
An independent audit of the earlier draft dated 17 December 2026 covered
the proofs and exposition of all eight results and reproduced the finite checks.

\end{document}